\documentclass[a4paper,10pt,reqno]{amsart}
\usepackage{amssymb,amsmath,amsthm,amsfonts}
\usepackage[margin=1in]{geometry}
\usepackage{booktabs}
\usepackage[hidelinks]{hyperref}
\newcommand{\one}{\mathbf{1}}

\numberwithin{equation}{subsection}
\theoremstyle{plain}% default
\newtheorem{thm}{Theorem}[section]
\theoremstyle{definition}\newtheorem{lemma}[thm]{Lemma}
\theoremstyle{definition}\newtheorem{prop}[thm]{Proposition}

\newtheorem*{theorem-non}{Theorem}

\theoremstyle{definition}

\newtheorem{example}{Example}[section]

\theoremstyle{remark}
\newtheorem*{rem}{Remark}

\newcommand{\BWshortstandalone}{}
\title{Multiplicities of short vectors in Barnes--Wall lattices}
\begin{document}
\begin{abstract}
Let $D$ be the minimum squared norm of the Barnes--Wall lattice of rank $2^m$.
We determine the multiplicity of every shell strictly below $2D$.
We show that every vector of squared norm strictly between $D$ and $2D$ is a sum
of two minimal vectors. The unordered decomposition is unique except at $3D/2$,
where there are exactly $36$ choices. The proof uses the tensor construction of
Nebe, Rains and Sloane to subtract a minimal vector and reduce the squared norm.
\end{abstract}
\maketitle

\section{Introduction}
Let $BW_m$ denote the Barnes--Wall lattice of rank $n=2^m$, scaled to have
minimum squared norm $D=2^{\lfloor m/2\rfloor}$. We write
\[
 N_m(s)=\bigl|\{x\in BW_m : \|x\|^2=s\}\bigr|
\]
for the multiplicity of the shell at $s$. A vector attaining $D$ is called
a minimal vector. We count $x$ and $-x$ separately.

Nebe \cite[\href{https://arxiv.org/pdf/2603.23133v2\#page=5}{Theorem~3.3}]{nebe}
proved that there is no squared norm strictly between $D$ and $3D/2$.
Cao, Hu, Huang and Yang \cite[\href{https://arxiv.org/pdf/2610.15288v1\#page=2}{Theorem~1.1}]{chhy}
determined the full list in $(D,2D)$. In our normalization it is
\[
 s_j=(2-2^{1-j})D,\qquad 2\le j\le\lfloor m/2\rfloor .
\]
To convert their notation, divide $2d_m-2^k$ by $d_m=2^{m-1}$ and set
$j=m-k$. The resulting ratio is $s_j/D$.
The present question is how many vectors occur at each of these squared norms.

For two minimal vectors $u$ and $v$, the identity
$\|u+v\|^2=2D+2\langle u,v\rangle$ suggests counting pairs with inner
product $-D/2^j$. The constructions in \cite[\href{https://arxiv.org/pdf/2610.15288v1\#page=11}{Section~5}]{chhy}
give a pair for each $s_j$. To count the shell we must show that \emph{every}
vector in it arises this way and determine how often it is counted.

Write $\genfrac{[}{]}{0pt}{}{m}{r}_2$ for the number of $r$-dimensional linear
subspaces of $\mathbb F_2^m$. Put
\[
 K_m=\prod_{i=1}^m(2^i+2),\qquad
 a_r=2^{r(r+1)/2}\genfrac{[}{]}{0pt}{}{m}{r}_2,\qquad
 \genfrac{[}{]}{0pt}{}{m}{r}_2=\prod_{i=0}^{r-1}\frac{2^m-2^i}{2^r-2^i}.
\]

\begin{thm}\label{bwshort:mainshort}
For $m\ge4$, the positive shells of $BW_m$ below $2D$ have multiplicities
\[
\begin{array}{lcc}
\toprule
\text{Squared norm }s& N_m(s)&\text{Unordered decompositions for }s>D\\
\midrule
D&K_m&\text{--}\\
s_2=3D/2&K_m a_4/72&36\\
s_j\quad(3\le j\le\lfloor m/2\rfloor)&K_m a_{2j}/2&1\\
\bottomrule
\end{array}
\]
For $D<s<2D$, every vector in the shell is a sum of two minimal vectors.
The last column counts such decompositions of a fixed vector, up to order.
\end{thm}

The number $K_m$ is the classical kissing number. It follows at once from
$K_1=4$ and $K_{m+1}=(2^{m+1}+2)K_m$ in
\cite[\href{https://arxiv.org/pdf/2603.23133v2\#page=6}{Lemma~3.4}]{nebe}.
The factor $a_{2j}$ counts the choices of a second summand once the first is fixed.
The exceptional denominator $72$ comes from the $35$ planes through the origin
in a four-dimensional binary space, together with one original pair and two
orders for each pair.

The proof uses two features of the Barnes--Wall lattices. First, for $j\ge2$
the tensor basis allows us to subtract a minimal vector $u$ from any $x$ of
squared norm $s_j$ so that
\[
 0<\|x-u\|^2\le s_{j-1},\qquad s_1=D.
\]
At $s_2$ this already gives a decomposition into two minimal vectors.
At a higher shell, induction gives at most three summands. The second feature
is the freedom to choose among the $36$ decompositions at $s_2$. We use
this freedom to replace three summands by two.

\ifdefined\BWshortstandalone\newpage\fi
\section{Subtracting a minimal vector}\label{bwshort:sec:descent}
\subsection{Tensor coordinates}
We use the balanced construction of Nebe, Rains and Sloane
\cite[\href{https://arxiv.org/pdf/math/0207186v1\#page=4}{Theorem~2.1 and pp.~4--5}]{nrs}.
Its generator over $\mathbb Z[\sqrt2]$ is
\[
 G_m=T^{\otimes m},\qquad T=\begin{pmatrix}\sqrt2&0\\1&1\end{pmatrix}.
\]
Index the columns by $v\in V=\mathbb F_2^m$ and each row by the set $S$ of positions
in which the first row of $T$ is chosen. In this notation the entry formula
of \cite[p.~2]{rtg} reads
\[
 G_S(v)=(\sqrt2)^{|S|}y_S(v),\qquad
 y_S(v)=\prod_{i\in S}(1-v_i).
\]
Here the bits are evaluated as integers, so $y_S$ is the indicator of the
coordinate subspace on which all bits in $S$ vanish.

The rational and purely irrational parts of the balanced lattice are $R_m$
and $\sqrt2 Q_m$, where
\[
 R_m=\bigoplus_S\mathbb Z B_S,\quad B_S=2^{\lceil |S|/2\rceil}y_S,\qquad
 Q_m=\bigoplus_S\mathbb Z C_S,\quad C_S=2^{\lfloor |S|/2\rfloor}y_S .
\]
In particular $B_S$ is $G_S$ for even $|S|$ and $\sqrt2 G_S$ for odd $|S|$.
These are the coordinate bases of Barnes and Wall
\cite[\href{https://www.cambridge.org/core/services/aop-cambridge-core/content/view/EDBA33FC37AF9EB9B779AE55222A8990/S1446788700025064a.pdf/some-extreme-forms-defined-in-terms-of-abelian-groups.pdf\#page=4}{Theorem~3.1(ii)}]{bw}. In the notation of Nebe
\cite[\href{https://arxiv.org/pdf/2603.23133v2\#page=2}{Proposition~2.2(b)},
\href{https://arxiv.org/pdf/2603.23133v2\#page=3}{Theorem~2.3 and Remark~2.4}]{nebe},
$R_m=\Delta_m$ and $Q_m=\Lambda_m$. They are similar, with minima $n$ and $n/2$,
respectively. Following the scale of \cite[pp.~2--3]{rtg}, we take
\[
 BW_m=c_mR_m,\qquad c_m=2^{-\lceil m/2\rceil/2},\qquad c_m^2n=D.
\]

\subsection{A choice of odd coordinates}
Let $H_A$ act on the right by
$H=2^{-1/2}\left(\begin{smallmatrix}1&1\\1&-1\end{smallmatrix}\right)$
in the tensor positions indexed by $A$ and by the identity elsewhere.
Since $TH$ is $T$ with its two rows interchanged, $G_SH_A=G_{S\triangle A}$,
where $S\triangle A$ is the symmetric difference. If $|A|$ is even,
$|S\triangle A|$ has the same parity as $|S|$, so
\[
 B_SH_A=B_{S\triangle A}.
\]
Thus $H_A$ is an orthogonal automorphism of $R_m$ in this case.

\begin{lemma}\label{bwshort:lem:oddhere}
If $a\in R_m$ and $0<\|a\|^2<2n$, there is a set $A$ of even size
such that every entry of $aH_A$ is odd.
\end{lemma}
\begin{proof}
The minimum of $2Q_m$ is $4(n/2)=2n$, so $a\notin 2Q_m$.
Write $a=\sum_S z_SB_S$. The basis of $2Q_m$ is given by
\[
 2C_S=\begin{cases}
  2B_S & |S|\text{ even},\\
  B_S & |S|\text{ odd}.
 \end{cases}
\]
Consequently $z_A$ is odd for some $A$ of even size. Applying $H_A$ moves
this coefficient to $B_\varnothing=\one$, the all-ones row. Every other
$B_S$ has only even entries, so $aH_A\equiv\one\pmod 2$.
\end{proof}

\begin{prop}\label{bwshort:lem:shortdescent}
If $x\in BW_m$ and $D<\|x\|^2<2D$, there is a minimal vector $u$ such that
\[
 0<\|x-u\|^2\le 2\|x\|^2-2D<\|x\|^2.
\]
\end{prop}
\begin{proof}
Write $x=c_ma$ and use Lemma~\ref{bwshort:lem:oddhere} to put $b=aH_A$.
Choose $s_v\in\{1,-1\}$ with $s_v\equiv b_v\pmod4$ at each coordinate.
We first check that the sign vector $s$ is in $R_m$.

Put $q(v)=(b_v-1)/2\bmod 2$. This function is a Boolean polynomial of degree
at most two. Indeed, the coefficient of $B_\varnothing$ in $b-\one$ is even,
and $B_S$ has a factor of four whenever $|S|\ge3$. After division by two and
reduction modulo two only terms of degree at most two remain.
Since $b_v\equiv1+2q(v)\pmod4$, the chosen sign is $s_v=(-1)^{q(v)}$.
Such quadratic sign changes preserve $R_m$
by \cite[\href{https://arxiv.org/pdf/math/0001038v2\#page=4}{Theorem~2.2}
and \href{https://arxiv.org/pdf/math/0001038v2\#page=15}{Proposition~5.3}]{cliff},
since they preserve the balanced lattice and are rational.
Applying the sign change to $\one$ gives $s\in R_m$ with $\|s\|^2=n$.

Now $b_v+s_v\equiv2\pmod4$ for every $v$, so $\|b+s\|^2\ge4n$.
The parallelogram identity gives
\[
 \|b-s\|^2=2\|b\|^2+2n-\|b+s\|^2\le2\|b\|^2-2n.
\]
Take $u=c_msH_A^{-1}$. Scaling the inequality gives the desired bound.
The residual is nonzero since $\|x\|^2>D$, and the last inequality follows
from $\|x\|^2<2D$.
\end{proof}

In particular, if $\|x\|^2=s_j$, then $\|x-u\|^2\le 2s_j-2D=s_{j-1}$.

\ifdefined\BWshortstandalone\newpage\fi
\section{Counting pairs of minimal vectors}
\subsection{Unit coordinates}
For the counting argument divide lengths by $\sqrt D$. We use the isometric
copy of $BW_m/\sqrt D$ given by
\[
 L=\begin{cases}
  R_m/\sqrt{2^m}&m\text{ even},\\
  Q_m/\sqrt{2^{m-1}}&m\text{ odd}.
 \end{cases}
\]
The similarity of $R_m$ and $Q_m$ makes this choice possible.
It has the advantage that the point vector $e_0$ at the origin of $V$ is
minimal for either parity of $m$. Write $\one_A$ for the indicator
of $A\subseteq V$. An affine $r$-flat is a translate of an $r$-dimensional
linear subspace of $V$.

To identify these coordinates with the usual description of the minima,
apply \cite[\href{https://arxiv.org/pdf/2603.23133v2\#page=2}{Definition~2.1 and Theorem~2.3}]{nebe}.
For both parities the generators of $L$ are
$2^{-\lfloor r/2\rfloor}\one_A$ for affine $r$-flats $A$.
When $r$ is odd, split $A$ into two parallel $(r-1)$-flats.
The coefficient stays the same, so the even-dimensional flats suffice.
This is precisely the generating set of
\cite[\href{https://arxiv.org/pdf/0901.0970v2\#page=24}{Definition~9.12}]{griess}
after normalizing the coordinate vectors to length one.

By Broué and Enguehard
\cite[\href{https://www.numdam.org/article/ASENS_1973_4_6_1_17_0.pdf\#page=15}{Théorème~II.2(1)}]{be}
and Griess \cite[\href{https://arxiv.org/pdf/0901.0970v2\#page=24}{Proposition~9.13}]{griess},
the minimal vectors of $L$ are exactly the vectors
\[
 u_v=\begin{cases}
 2^{-j}(-1)^{q(v)}&v\in A,\\
 0&v\notin A,
 \end{cases}
 \qquad \dim A=2j,\qquad 0\le j\le\lfloor m/2\rfloor,
\]
where $q$ is a Boolean polynomial of degree at most two in affine coordinates
on $A$. Such a polynomial extends to $V$ by extending a basis of the direction
space of $A$ to one of $V$. Affine permutations of $V$ and quadratic sign
changes preserve $L$ by \cite[Theorem~2.2 and Proposition~5.3]{cliff}.
The automorphism group is transitive on the minimal vectors
\cite[\href{https://www.numdam.org/article/ASENS_1973_4_6_1_17_0.pdf\#page=21}{Théorème~II.4(2)}]{be},
as recalled in \cite[\href{https://arxiv.org/pdf/2603.23133v2\#page=3}{Theorem~2.5}]{nebe}.

\begin{lemma}\label{bwshort:prop:pairs}
The nonzero inner products between minimal vectors of $L$ are $\pm2^{-j}$
for $0\le 2j\le m$. A fixed minimal vector has $a_{2j}$ partners of inner
product $-2^{-j}$. Every such ordered pair can be carried to
$(e_0,-2^{-j}\one_U)$ for a fixed linear $2j$-space $U$.
\end{lemma}
\begin{proof}
Take the first vector to $e_0$. Its inner product with the second vector is
the entry at zero. To obtain $-2^{-j}$, the support must be a $2j$-flat
through zero, hence a linear subspace. Put $r=2j$. There are
$\genfrac{[}{]}{0pt}{}{m}{r}_2$ choices of support. For each, the negative sign at zero fixes
the constant term of $q$. Its $r$ linear and $\binom r2$ squarefree quadratic
coefficients are free. Thus the number of partners is
\[
 \genfrac{[}{]}{0pt}{}{m}{r}_2\,2^{r+\binom r2}
 =\genfrac{[}{]}{0pt}{}{m}{r}_2\,2^{r(r+1)/2}=a_r.
\]
This is the count by support dimension in
\cite[\href{https://www.numdam.org/article/ASENS_1973_4_6_1_17_0.pdf\#page=17}{Corollaire~1 to Théorème~II.2}]{be}
restricted to supports containing zero and a prescribed sign there.

A linear permutation takes the support to $U$ while fixing zero. The sign
change defined by the nonconstant part of the transported polynomial $q$, extended to $V$ with value
zero at the origin, fixes $e_0$ and makes the partner negative throughout $U$.
\end{proof}

\subsection{How many pairs give the same sum?}
\begin{prop}\label{bwshort:prop:shortfib}
A sum of two minimal vectors of $L$ with inner product $-2^{-j}$ has
$36$ unordered decompositions into minimal vectors if $j=2$, and exactly
one if $j\ge3$.
\end{prop}
\begin{proof}
By Lemma~\ref{bwshort:prop:pairs} we may take the sum to be
$w=e_0-2^{-j}\one_U$. Its entry at zero is $1-2^{-j}$.
Every minimal vector other than $e_0$ has entry at zero at most $1/2$.
If neither summand is $e_0$, two entries of $1/2$ give one, and every other
choice gives at most $1/2+1/4=3/4$. For $j\ge3$ the required entry lies in
$[7/8,1)$, so one summand must be $e_0$. This determines the other.

For $j=2$ write $W=U$. Now $w_0=3/4$, so any other decomposition has
entries $1/2$ and $1/4$ at zero. The two summands have these respective
absolute values everywhere on their supports. They cannot cancel outside
$W$, so both supports lie in $W$. The first is a plane $P$ through zero.
At its other three points the first summand must be negative since $w_v=-1/4$.
Thus the two summands are
\[
 a_P=e_0-\tfrac12\one_P,\qquad
 b_P=\tfrac12\one_P-\tfrac14\one_W.
\]
Conversely, $a_P$ is minimal since every Boolean function on a plane is
quadratic, with basis $1,x,y,xy$. Then $b_P=w-a_P$ belongs to $L$, and
its sixteen nonzero entries have absolute value $1/4$, so it too is minimal.
The $\genfrac{[}{]}{0pt}{}{4}{2}_2=(15\cdot14)/(3\cdot2)=35$ planes give
distinct pairs. The original pair brings the total to $36$.
\end{proof}

\ifdefined\BWshortstandalone\newpage\fi
\section{From three summands to two}
The extra decompositions in Proposition~\ref{bwshort:prop:shortfib} allow us
to change two summands so that one of them combines with the third to give
a minimal vector.

\begin{lemma}\label{bwshort:prop:three}
Let $x$ be a sum of three minimal vectors of $L$ with $1<\|x\|^2<2$.
Then $x$ is a sum of two minimal vectors of $L$.
\end{lemma}
\begin{proof}
If two summands have inner product at most $-1/2$, their sum has squared
norm at most one. It cannot be zero since then $\|x\|^2=1$. Hence it is minimal.

Otherwise, by Lemma~\ref{bwshort:prop:pairs} each of the three pairwise
inner products is either $-1/4$ or at least $-1/8$.
Their sum is $(\|x\|^2-3)/2<-1/2$. Since
\[
 -\tfrac14-\tfrac18-\tfrac18=-\tfrac12,
\]
at least two of them equal $-1/4$. Their sum is already $-1/2$, so the remaining
inner product must be negative.
Take the summand common to these two pairs to $e_0$ and one of the other
summands to $-\one_W/4$ by Lemma~\ref{bwshort:prop:pairs}. For the third
summand $u$ we now have
\[
 x=e_0-\tfrac14\one_W+u,\qquad
 u_0=-\tfrac14,\qquad \langle u,-\tfrac14\one_W\rangle<0.
\]
Since $u_0=-1/4$, the support of $u$ is a four-dimensional subspace $U$.
On $T=U\cap W$ its entries are $\pm1/4$. The last inequality gives
\[
 0>\langle u,-\tfrac14\one_W\rangle=-\tfrac14\sum_{v\in T}u_v,
 \qquad\text{so}\qquad \sum_{v\in T}u_v>0.
\]
Thus the set $E$ of points of $T$ with positive entry has size greater
than $|T|/2$, and $0\notin E$.

Choose $p\in E$. Since $E$ and $E+p$ each contain more than half of $T$,
they intersect. Choose $r$ in the intersection. Then $p,r,p+r$ are distinct
nonzero points of $E$, so $P=\{0,p,r,p+r\}$ is a plane in $W$.
Use its decomposition $e_0-\one_W/4=a_P+b_P$ from
Proposition~\ref{bwshort:prop:shortfib}. We obtain
\[
 \langle u,a_P\rangle
 =u_0-\tfrac12\sum_{v\in P}u_v
 =-\tfrac14-\tfrac12\left(-\tfrac14+3\cdot\tfrac14\right)
 =-\tfrac12.
\]
It follows that $\|u+a_P\|^2=1$, so $x=(u+a_P)+b_P$ is the desired sum.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{bwshort:mainshort}]
Use the shell list of \cite[Theorem~1.1]{chhy} and induct on $j\ge2$.
For $\|x\|^2=s_j$, Proposition~\ref{bwshort:lem:shortdescent} gives
$x=u+y$ with $u$ minimal and $0<\|y\|^2\le s_{j-1}$.
If $y$ is minimal we are done. This includes $j=2$.
Otherwise $\|y\|^2=s_i$ for some $2\le i<j$.
By induction $y$ is a sum of two minimal vectors.
After dividing lengths by $\sqrt D$, Lemma~\ref{bwshort:prop:three}
reduces the three summands of $x$ to two.

For a sum of squared norm $s_j$ the two summands have inner product
$-2^{-j}$ in unit coordinates. By Lemma~\ref{bwshort:prop:pairs} there
are $K_m a_{2j}$ ordered pairs. Each unordered pair gives two orders,
since the summands are distinct. Proposition~\ref{bwshort:prop:shortfib}
therefore gives
\[
 N_m(s_j)=
 \begin{cases}
 K_m a_4/(2\cdot36)&j=2,\\
 K_m a_{2j}/2&3\le j\le\lfloor m/2\rfloor .
 \end{cases}
\]
Together with the kissing number $K_m$ this proves the theorem.
\end{proof}

\begin{rem}
The counting argument also describes the symmetry of each shell, a question
raised in \cite[\href{https://arxiv.org/pdf/2610.15288v1\#page=15}{Section~7}]{chhy}.
Given two vectors of squared norm $s_j$, choose a decomposition of each and
order the summands. Lemma~\ref{bwshort:prop:pairs} sends one ordered pair to
the other by a lattice automorphism. It therefore sends one sum to the other.
Thus each positive shell below $2D$ is a single orbit, including the minimal
shell by \cite[Theorem~2.5]{nebe}.
\end{rem}

\ifdefined\BWshortstandalone\newpage\fi
\section{Theta coefficients and examples}
With $q=e^{2\pi i\tau}$ write $\Theta_{BW_m}(\tau)=\sum_{x\in BW_m}q^{\|x\|^2/2}$.
Theorem~\ref{bwshort:mainshort} gives
\[
 \Theta_{BW_m}(\tau)=1+K_m q^{D/2}
 +\frac{K_ma_4}{72}q^{3D/4}
 +\sum_{j=3}^{\lfloor m/2\rfloor}\frac{K_ma_{2j}}2 q^{(1-2^{-j})D}
 +O(q^D).
\]

\begin{example}[Ranks $16$ and $128$]
For $m=4$, the only four-dimensional subspace is $V$ itself. Since
$K_4=4320$ and $a_4=2^{10}$, we obtain
\[
 N_4(6)=\frac{4320\cdot 2^{10}}{72}=61\,440.
\]
For $m=7$ we have $D=8$, $\genfrac{[}{]}{0pt}{}{7}{4}_2=11\,811$
and $\genfrac{[}{]}{0pt}{}{7}{6}_2=127$. The two different divisors occur in the same lattice.
\[
\begin{array}{crr}
\toprule
s&\text{Counting formula}&N_7(s)\\
\midrule
8&K_7&1\,260\,230\,400\\
12&K_7\cdot11\,811\cdot2^{10}/72&211\,691\,822\,284\,800\\
14&K_7\cdot127\cdot2^{21}/2&167\,823\,813\,692\,620\,800\\
\bottomrule
\end{array}
\]
These coefficients agree with the tabulations in
\cite[\href{https://oeis.org/A008409}{A008409} and \href{https://oeis.org/A100004}{A100004}]{oeis}.
\end{example}

\begin{example}[Rank $1024$]
Here $m=10$ and $D=32$. The squared norms above the minimum and below
$64$ are $48,56,60,62$. To evaluate the formula, use
\[
 \genfrac{[}{]}{0pt}{}{10}{4}_2=\genfrac{[}{]}{0pt}{}{10}{6}_2=53\,743\,987,\qquad
 \genfrac{[}{]}{0pt}{}{10}{8}_2=174\,251,\qquad
 \genfrac{[}{]}{0pt}{}{10}{10}_2=1.
\]
For instance, $60=(2-2^{-3})32$ corresponds to $j=4$. An eight-dimensional
support contributes $2^{8+\binom82}=2^{36}$ signs once the sign at zero has
been fixed. The two orders give the same sum, so
\[
 N_{10}(60)=\frac{K_{10}\cdot174\,251\cdot2^{36}}{2}.
\]
The table lists all positive shells below $64$. The middle column gives
the corresponding exponent of $q$.
\[
\begin{array}{crr}
\toprule
s& s/2 & N_{10}(s)\\
\midrule
32&16&171\,466\,837\,323\,724\,800\\
48&24&131\,062\,207\,659\,482\,744\,075\,059\,200\\
56&28&9\,662\,954\,446\,318\,343\,755\,165\,964\,697\,600\\
60&30&1\,026\,609\,466\,919\,275\,783\,781\,819\,508\,326\,400\\
62&31&3\,088\,871\,938\,710\,097\,859\,566\,961\,374\,003\,200\\
\bottomrule
\end{array}
\]
\end{example}

\end{document}